\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo,amsmath,amssymb,amsthm,geometry,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,56,79}
\definecolor{teal}{RGB}{8,95,95}
\usepackage[colorlinks=true,linkcolor=teal,urlcolor=teal,citecolor=teal,pdftitle={Axis-parallel squares in the Gaussian primes}]{hyperref}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathrm N}
\newcommand{\PP}{\mathfrak p}
\newcommand{\qq}{\mathfrak q}
\newcommand{\OO}{\mathcal O}
\newcommand{\CC}{\mathcal C}
\newcommand{\HH}{\mathcal H}

\newcommand{\cD}{\mathcal D}

\newcommand{\one}{\mathbf 1}
\newcommand{\bn}[2]{\lVert #1\rVert_{#2}}
\newcommand{\sg}{\mathfrak S}
\newcommand{\vol}{\operatorname{vol}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\subhead}[1]{\par\medskip\noindent{\color{ink}\bfseries #1}\quad}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\color{ink}\bfseries Axis-parallel squares in the Gaussian primes\\[5pt]}
{\large Nempnett Thrubwell}
\end{center}
\medskip
\noindent
We give an asymptotic for axis-parallel squares in the Gaussian primes, all of whose coordinates lie between $1$ and $N$. The proof combines ideas of Green and Sawhney with the very recent idea of using degree-lowering arguments (Peluse, Prendiville) on bilinear forms, thus bypassing the need for inverse theorems for (higher-dimensional) Gowers norms.

\section{Statements and constants}
This paper concerns axis-parallel squares in the Gaussian primes. An argument for the main result had been sketched out by Green and Sawhney in 2025 (B. Green, personal communication) conditional on an inverse theorem for a directional Gowers norm (with derivatives in directions $(0,1), (1,0), (1,1)$). According to B. Green, a document containing an AI-generated proof of such an inverse theorem was provided to him by J. Leng in late summer 2026. A recent manuscript of Pei uses degree-lowering arguments to bypass the need for inverse theorems in, for example, the Green-Tao theorem. Here we use a variant of that method in the Gaussian primes.

Write $\OO=\Z[i]$, $\N z=|z|^2$, and $\mathcal A_N=[1,N]^2\cap\Z^2$, identified with a subset of $\OO$. The weight $\Lambda(z)$ is $\log\N\PP$ if $(z)=\PP^j$ for a prime ideal $\PP$ and $j\ge1$, and zero otherwise, including at zero. Put $J=\{0,1,i,1+i\}$, $L=\log N$, $\ell=\log\log N$, and $c_K=4/\pi$. All logarithms are natural.

\begin{theorem}\label{main}
For positive integral side lengths, counting each square once, we obtain
\begin{align}
 \sum_{\substack{x,y,d\ge1\\x+d,y+d\le N}}
 \prod_{j\in J}\Lambda(x+iy+jd)
 &=\frac{c_K^4\sg_\parallel}{3}N^3+
 O\left(\frac{N^3\ell^{O(1)}}{L}\right),\label{weighted}\\
 \#\{\text{axis-parallel prime squares in }\mathcal A_N\}
 &=\frac{c_K^4\sg_\parallel}{48}\frac{N^3}{L^4}
 \left(1+O\left(\frac{\ell^{O(1)}}{L}\right)\right).\label{unweighted}
\end{align}
Here $\sg_\parallel=\prod_p\beta_p>0$ converges absolutely, with
\[
 \beta_2=4,\qquad
 \beta_p=\begin{cases}
 \displaystyle\frac{(p-1)^2+(p-1)(p-4)^2}{p^3(1-1/p)^8},
       &p\equiv1\pmod4,\\[6pt]
 \displaystyle\frac{p^2-1+(p-1)(p^2-4)}{p^3(1-1/p^2)^4},
       &p\equiv3\pmod4 .
 \end{cases}
\]
\end{theorem}
Tao \cite{Tao} proved existence for arbitrary fixed shapes with integer dilation. For the four maps above, a kernel in the three integral parameters has rank one. Its image under another map cannot have finite index in $\OO$. Thus Kai's Theorem 12.1 \cite{Kai} does not directly give \eqref{weighted}. Section~\ref{sec:all} treats the easier count over all orientations.

\subhead{The norm.}
Choose a prime $P$ between $100N$ and $200N$ and put $G=\F_P^2$. Interpret Gaussian multiplication modulo $P$ by its two integral coordinates. No field structure on $G$ is needed. Use zero extension from $\mathcal R_N=[-N,N]^2\cap\Z^2$. For a list of subgroups $\HH=(H_1,\ldots,H_d)$ define
\[
 \bn{g}{\HH}^{2^d}=\E_{z\in G,\,h_j\in H_j}
 \prod_{\omega\in\{0,1\}^d}\CC^{|\omega|}
 g(z+\omega\cdot h),\qquad \CC g=\overline g .
\]
Write $H,V,D_\pm$ for the lines generated by $1,i,1\pm i$. The notation $G^k$ within a list denotes $k$ copies of $G$. In particular $\bn{g}{G^k}= \bn{g}{U^k(G)}$. Our normalization differs from interval-normalized norms by bounded factors at each fixed order. Indeed a supported cube lifts to an integral cube by the parallelogram relations on all two-faces.

Let $Q=\exp(L^{1/10})$, $W=\prod_{p<Q}p$ and put
\[
 M(z)=c_K\frac{W^2}{\phi_K(W)}\one_{(z,W)=1},\qquad
 f=\one_{\mathcal R_N}(\Lambda-M),
 \qquad \phi_K(W)=|(\OO/W\OO)^\times|.
\]
\begin{theorem}\label{skew}
For either choice of diagonal,
\[
             \bn f{H,V,D_\pm}^8\ll L^{-1}\ell^{O(1)} .
\]
\end{theorem}
The first lowering gives a box norm of derivatives. With $\Delta_hg(z)=g(z)\overline{g(z+h)}$, the quantity reached is
\[
 \bn{g}{H,V,G^k}^{2^{k+2}}
 =\E_{h_1,\ldots,h_k\in G}
       \bn{\Delta_{h_1}\cdots\Delta_{h_k}g}{H,V}^{4}.
\]
Two more such steps lead to a full $U^d$ norm, possibly of very high fixed order. The second induction then reduces $d$ to two. The crucial point is that the opposite vertex is alone in its Hamming layer, as explained in Corollary~\ref{fullstep}. No Gowers inverse theorem is used. Proposition~\ref{test} gives the precise reduction to the ordinary box norm. It suffices to test the function after averaging separately on short intervals in residue classes. We do not need to estimate the entire unaveraged two-direction norm.

\section{A weight that permits iteration}\label{sec:weight}
Take $X=2N^2$ and $Y=X^{1/2}\exp(-(\log\log X)^2)$. Sums over $\PP\qq=(z)$ count ordered pairs of prime ideals. For $t=\N z$ with $1\le t\le X$, put
\begin{align*}
 B(z)&=\frac{\log t}{2}\sum_{\substack{\PP\qq=(z)\\\N\PP,\N\qq\ge Y}}1,\\
 b_0(t)&=\begin{cases}\log\left(\dfrac{\log(t/Y)}{\log Y}\right)& t\ge Y^2,\\0&t<Y^2,\end{cases}\\
 C(z)&=b_0(t)M(z),\qquad
 F=\one_{\mathcal R_N}(\Lambda+B-C-M).
\end{align*}
Set both corrections to zero at zero. The advantage is that $\Lambda+B$ is essentially the logarithmic weight on elements with no prime ideal factor below $Y$, while $(1+b_0)M$ has the same local density. Lemma~\ref{match} proves this matching. We have $\|F\|_\infty\ll L$, since $b_0\ll\ell^2/L$ and $\|M\|_\infty\ll\log Q$. Moreover
\begin{equation}\label{l1}
 \sum_{z\in\mathcal R_N}(B(z)+C(z))\ll N^2\ell^2/L .
\end{equation}
For fixed $Y\le\N\PP\le X/Y$, Chebyshev's bound gives $O(X/(L\N\PP))$ possible prime ideals $\qq$, since $\log(X/\N\PP)\asymp L$. Allow four associates and a weight $O(L)$. By partial summation the sum of $1/\N\PP$ in this range is $O(\ell^2/L)$. For $C$ use $\sum_{\mathcal R_N} M\ll N^2$ by the elementary sieve calculation in Section~\ref{sec:ordinary}.

\begin{prop}\label{strong}
For every fixed $k\ge0$, $A>0$ and every sublist $\mathcal E$ of $(H,V,D_+)$, with $|\mathcal E|+k\ge 3$,
\[
                         \bn F{\mathcal E,G^k}\ll_{k,A} L^{-A}.
\]
The same assertion holds with $D_-$.
\end{prop}
Only the lists reached by successively deleting $D_+,H,V$ are needed. We prove the more general assertion because the shifts are identical. For $D_-$ apply conjugation. The strength of Proposition~\ref{strong} allows us to count squares with $M+F$ using ordinary Cauchy--Schwarz, even with logarithmically large weights on the other three corners. We remove the correction only once, after counting.

\subhead{Convention on savings.}
Call a normalized quantity negligible if it is $O_A(L^{-A})$ for every fixed $A>0$. All dimensions in an argument are fixed before taking $N$ large. The following device keeps the order of parameter choices explicit. Along an arbitrary sequence with $N\to\infty$, call a nonnegative quantity large if it is at least $L^{-c}$ for some fixed $c$. Failure of negligibility gives largeness on a subsequence. Write $T\gg_{\log}1$ for this lower bound and $T\ll_{\log}1$ for an upper bound by some fixed power of $L$. We will also use scales larger than every fixed power of $L$, called superlogarithmic below. A fixed number of polynomial losses preserves largeness. Bounds with an arbitrary prescribed exponent, uniform in ranges, follow by the diagonal subsequence argument in Proposition~\ref{lower}.

\section{Box estimates and averaging progressions}\label{sec:boxes}
For a multiset $A$ in $G$ let $\mu_A$ be the law of $a^1-a^0$ for independent uniform samples from $A$. When a multiset occurs in a norm use $\mu_A$ as the increment law. Write $[T]_*=\{n\in\Z:|n|\le\lfloor T\rfloor\}$, and identify an integral square with a set of Gaussian integers. All multiset sums include multiplicities.

\subhead{Simultaneous shifts.}
Suppose an average in variables $w$ consists of a target $g(Z(w))$ and $m$ groups of 1-bounded factors. Suppose group $j$ is unchanged by $w\mapsto w+T_j s_j$, with $T_j$ linear, and the target argument changes by $L_j s_j$. Average independently over $s_j$ from arbitrary finite sets. Translating simultaneously by $\sum_jT_js_j$ makes group $j$ independent of $s_j$. For fixed $w$ the ordinary box Cauchy--Schwarz inequality and then Jensen bound the $2^m$-th power of the original average in modulus by the mean of
\begin{equation}\label{csbox}
 \E_{s^0,s^1}\prod_{\omega\in\{0,1\}^m}
 \CC^{|\omega|}g\left(Z(w)+\sum_j L_js_j^{\omega_j}\right).
\end{equation}
This expression is pointwise nonnegative, by first averaging a pair of samples. If one component of $w$ is $v\in\Z[i]$ on scale $T$, use counting measure divided by $T^2$ on that coordinate and retain its cutoff in the integrand. Shifts $O_m(T)$ allow the outer average over a fixed enlargement of the support with an $O_m(1)$ normalization loss.

Here and below a box cutoff on $v$ or a character times a box cutoff is harmless when $m\ge2$. To see this, take the box norm in the independent $s_j$ variables before raising to the power $2^m$. Expand the cutoff on a torus of side $\gg_m T$ containing all shifted arguments. Its Fourier $\ell^1$ norm is $O_m(\log^2(2T))$ by the geometric sum bound. Each character of $v+\sum_j (T_js_j)_v$ is a product of one-variable phases and is an isometry of that box norm. The triangle inequality removes the cutoff. The identical argument applies to a character of $Z$ or any other linear variable. For a cutoff on the product $uv$ we first expand on $G$, keeping $u$ fixed. When sharp support on $\mathcal R_N$ is used we only sum over $|uv|\ll N$ with coordinates of modulus $<P/2$ before the shifts.

Two positivity rules will be used repeatedly. The base distribution in \eqref{csbox} may be dominated pointwise by a multiple of uniform measure. Also one can dominate each one-sample law $L_js_j$ by a multiple of a uniform law, paying the square of that multiple. For the latter, keep some other pair of samples available for the nonnegativity argument. With uniform base an extra unrestricted direction can always be appended by Jensen, squaring the previous bound. Translating the uniform base by the sum of the zero samples identifies \eqref{csbox} with the box moment defined above.

\subhead{One separation inequality.}
We give the common Cauchy--Schwarz argument used both for concatenation here and for the three shifts in Section~\ref{sec:window}. This is the finite group operation of \cite[Lemma 6.1]{KKL}, allowing mixed inputs as in \cite[Appendix A]{App}.

Let $z$ be uniform on any finite abelian group. Sample an index $i$, and given $i$ draw increments $u_1,\ldots,u_s$ independently with laws $\mu_{A_j(i)}$. Write $u_I=\sum_{j\in I}u_j$. For a target $S$ and fixed 1-bounded functions $f_I$ independent of the samples and the index put
\[
 \mathcal L(S)=\E_{i,u,z}S(z)\prod_{\varnothing\ne I\subseteq[s]}f_I(z+u_I),
 \qquad D_u S(z)=\prod_{I\subseteq[s]}\CC^{|I|}S(z+u_I).
\]
Use $D_\varnothing S=S$. Write $\mathcal B_{A_1,\ldots,A_s}(S)$ for the pure moment $\E_{u,z}D_uS(z)$ at a fixed list of multisets. Then
\begin{equation}\label{mixearly}
 |\mathcal L(S)|^{2^s}\le\E_i\mathcal B_{A_1(i),\ldots,A_s(i)}(S) \qquad(s\ge1).
\end{equation}
Indeed fix $i$ and write $u_j=a_j^1-a_j^0$. Translate the base so that the argument at $I$ is $z+\sum_{j\in I}a_j^1+\sum_{j\notin I}a_j^0$. For each $j$ in turn, all factors with $I\ni j$ are independent of $a_j^0$. Discard them by Cauchy--Schwarz in the other variables, duplicating $a_j^0$. The surviving average after $s$ steps is the pure moment. Apply Jensen in $i$.

\begin{lemma}[Separating one entry]\label{sep}
Write $K(i)$ for the first $s-1$ entries and $A(i)$ for the last, where $s\ge1$. With $i_0,i_1$ independent copies of $i$,
\begin{equation}\label{separate}
 |\mathcal L(S)|^{2^{2s-1}}
 \le\E_{i_0,i_1}\mathcal B_{K(i_0),K(i_1),\,A(i_0)-A(i_1)}(S).
\end{equation}
For a 1-bounded target in a pure input moment, further entries independent of $i$ can be retained once each.
\end{lemma}
\begin{proof}
Write $h=u_s$ and $v=(u_1,\ldots,u_{s-1})$. Translate the base by $-h$. The singleton factor is now $f_{\{s\}}(z)$, and the others apart from the target are products of
\[
 F_{I,h}(z+v_I),\qquad
 F_{I,h}(t)=f_I(t-h)f_{I\cup\{s\}}(t),\quad
 \varnothing\ne I\subseteq [s-1].
\]
Apply Cauchy--Schwarz in $z$ to remove the singleton. Opening the square gives two independent draws $(i_b,h_b,v_b)$ for $b=0,1$. Conditional on $i_b,h_b$, this is a mixed average on $K(i_0),K(i_1)$ with target
\[
             S(z-h_0)\overline{S(z-h_1)} .
\]
The other factors are the $F_{I,h_0}$ and the conjugates of $F_{I,h_1}$ on their respective lists. Vertices meeting both lists have factor one. Apply \eqref{mixearly} on $2s-2$ entries and Jensen in the conditioned variables. Translate the base back by $h_0$. The increment $h_0-h_1$ has law $\mu_{A(i_0)-A(i_1)}$, independent of $v_0,v_1$ given $i_0,i_1$. This gives \eqref{separate}. For $s=1$ the opened square already gives the result. For additional fixed entries, condition on their increments $w$, apply the pure case to $D_w S$, and average back by Jensen.
\end{proof}

\subhead{Concatenation.}
The following consequence is the case of \cite[Proposition 6.2]{KKL} with the whole finite group as ambient set, iterated twice for four copies. We include the deduction to make independence clear.
\begin{lemma}\label{concat}
Let a fixed list of multisets $A_1(i),\ldots,A_s(i)$ depend on a common random index $i$ uniform on a finite set. Suppose the mean box moment of a 1-bounded function is large. There is a large mean box moment of bounded order in which every entry is a signed sum of two independently indexed copies of some $A_j$. We may instead require four such copies. Different entries may share indices. Conditional on the indices, all multiset samples are independent. Additional fixed subgroup directions can be retained exactly once each.
\end{lemma}
\begin{proof}
Keep a list of independent indices. Each varying entry is either a single $A_j(i)$ or a difference $A_j(i)-A_j(i')$ with distinct index labels. Initially all entries are single and have the same label. Choose a label with $r\ge1$ single entries. Condition on all other indices. Apply Lemma~\ref{sep} to the entire list involving that label, selecting one of its single entries for separation. Retain all other entries by the last assertion of the lemma and average back by Jensen.

The label is replaced by two independent labels, each carrying $r-1$ single entries. The selected entry becomes a difference. Each old difference involving the label is copied twice, once with each new label, so its two labels remain distinct. The sum of $2^r-1$ over the labels falls by one. After at most $2^s-1$ steps only differences remain, the order is bounded in terms of $s$, and the lower bound has lost only a fixed power. For the four-copy version repeat with the entire resulting tuple as one random index. The two independent tuples provide four independent indices in each new entry.
\end{proof}

\begin{lemma}\label{packing}
Let $M R\asymp N$ and $M$ be superlogarithmic. Suppose each varying entry is the law of
\[
                   s e+q_j(i)r e',\qquad s\in\F_P,\quad r\in[R]_* ,
\]
where $(e,e')$ is a fixed unimodular basis of the plane. Suppose $|q_j|\ll M$ and each marginal has density of $L^2$ norm $\ll_{\log}1$ relative to the uniform law on an integer interval $[-O(M),O(M)]$. If $R\gg M^{1/3}$, a large average as in Lemma~\ref{concat} implies a large box moment with these entries replaced by a bounded number of full-plane directions. Fixed directions are retained.
\end{lemma}
\begin{proof}
Use four copies. For four independent uniform coefficients $q_\nu$ of size $O(M)$ and a primitive $n\in\Z^4$ with $h=\|n\|_\infty\le M$, the probability of $q\cdot n=0$ is $O(1/(Mh))$. Indeed, reducing modulo a largest coefficient of $n$ imposes an index-$h$ congruence on the remaining three variables by primitivity. The last variable is determined. The chance of any nonzero relation of length at most $\rho M^{1/3}$ is $O(\rho^3)$ by summing over primitive vectors. The density hypothesis and Cauchy--Schwarz bound this exceptional probability by $L^{O(1)}\rho^{3/2}$ for the sampled coefficients, including any signs.

Take $\rho=L^{-B}$ with $B$ sufficiently large compared with the inverse power furnished by concatenation. Outside the exceptional set the number of preimages of any integer under $\sum q_\nu r_\nu$ is
\[
 \ll (1+R/(\rho M^{1/3}))^3\ll \rho^{-3} R^3/M
\]
by packing separated points in a three-dimensional affine plane. There are $O(1)$ lifts of a residue since $MR\asymp P$. Thus the transverse density is $O(\rho^{-3}/P)$, and the free $s$ makes the plane density $O(\rho^{-3}/P^2)$. Discard bad tuples by a union bound over the fixed list. Use the positivity rules above, appending a full direction if needed.
\end{proof}

\begin{lemma}[Interchanging the long and short variables]\label{switch}
Suppose $MR\asymp N$, both scales are superlogarithmic, and the varying list consists of at most two entries
\[
                   se+\epsilon_j q r e',\qquad \epsilon_j=\pm1,
\]
where $s,r$ are as in Lemma~\ref{packing} and $q$ is uniform on an integer interval of length $\asymp M$ in $[-O(M),O(M)]$. The same conclusion holds without the restriction $R\gg M^{1/3}$.
\end{lemma}
\begin{proof}
Only $R<M^{1/3}$ requires proof. Fix all constant increments, writing $g$ for the resulting derivative. In the varying cube write $h_j$ for the difference of two independent samples of $[R]_*$, $t_j$ for a uniform scalar, and $r_S=\sum_{j\in S}\epsilon_j h_j$. Its vertices are
\[
              g\left(z+\sum_{j\in S}t_j e+ q r_S e'\right),
\]
with the usual conjugations. The moment at fixed $q$ averaged over $h,t,z$ is nonnegative. Dominate its $q$-law by a constant times the law of $q_0-\sum_{S\ne\varnothing}k_S$ with $k_S$ independent uniform on $[M]_*$ and $q_0$ uniform on $[-C M,C M]\cap\Z$ for a sufficiently large fixed $C$.

Now fix $h,q_0$. Translate $z$ by $\sum_{S\ne\varnothing}(s_S e+r_S k_S e')$ and subtract $s_S$ from $t_{\min S}$ for each $S$, where $s_S$ is free. The $S$-vertex is independent of the pair $(s_S,k_S)$. Applying \eqref{csbox} leaves a box of $g$ with entries $s_S e+r_S k_S e'$. Each $r_S$ has point masses $O(1/R)$ by conditioning on one summand. Apply Lemma~\ref{packing} with the scales interchanged, retaining the constant increments as in Lemma~\ref{concat}.
\end{proof}

\section{Removing a line from a dual function}\label{sec:geo}
Let $\HH$ consist of $r\ge1$ distinct lines from $(H,V,D_+)$ and $k$ copies of $G$, with $d=r+k\ge3$. Designate the first line $e\F_P$, and denote the remaining lines by $d_j\F_P$. Each $(e,d_j)$ is unimodular. Write the first increment as $te$ and the others as $h_j$. For 1-bounded functions $g_S$ put
\[
 \cD(z)=\E_{t,h}\prod_{\varnothing\ne S\subseteq[d]}
      g_S\left(z+\one_{1\in S}te+\sum_{j\ge2,\,j\in S}h_j\right),
 \qquad g=g_{\{1\}}.
\]
Conjugations can be absorbed in the functions. Write $\mathcal E'$ for the list of the $r-1$ remaining lines.

\begin{prop}[Directional lowering]\label{lower}
Suppose $\bn g{\mathcal E',G^j}$ is negligible for every fixed sufficiently large $j$. Put $w(z)=\one_{\mathcal R_N}(z)\cD(z)$ on $\OO$, with $w(0)$ set to zero. For any fixed $A$ there is a fixed $C$ such that
\begin{align}
 \frac1{N^2}\sum_{|u|^2\asymp M}\left|\sum_{v\in\OO}w(uv)\right|
   &\ll L^{-A} &&(1\le M\le N L^{-C}),\label{type1}\\
 \frac1{N^2}\left|\sum_{|u|^2\asymp M}\sum_{v\in\OO}
       \alpha(u)\beta(v)w(uv)\right|
   &\ll L^{-A} &&(L^C\le M\le X^{3/8}) .\label{type2}
\end{align}
The coefficients in \eqref{type2} are arbitrary 1-bounded functions. The estimates hold also with $w$ multiplied by either $\log\N z$ or $1+b_0(\N z)$ for $z\ne0$.
\end{prop}

\begin{proof}
We prove the assertion by contradiction on sequences. We may arrange that $R=N/M$ is superlogarithmic in \eqref{type1}, and $M$ is superlogarithmic in \eqref{type2}, by taking the proposed constant $C$ to infinity on a sequence of counterexamples. Write $U=\sqrt M$, $T=N/U$, so $T/U=R$. Throughout the Type I and II estimates $M$ without an argument denotes a dyadic norm scale, distinct from the model $M(z)$. We may take $M\le |u|^2<2M$. The $v$-sum can be restricted to $[2T]_*^2$.

All three spatial weights, cut off at $\mathcal R_N$, have Fourier $\ell^1$ norm $O(L^3)$ on $G$. Indeed the square costs $O(L^2)$. For a radial factor $a$ on centred representatives extend $b_0$ constantly beyond $X$ and put the logarithm equal to zero at zero. Each coordinate first difference is $O((1+|z|)^{-1})$, also across the wrap by symmetry. Thus the sum of squared differences is $O(L)$ and Parseval gives $\sum_{\xi}|\xi|^2|\widehat a(\xi)|^2\ll L$ with centred integer frequency indices. Cauchy--Schwarz and $\sum_{\xi\ne0}|\xi|^{-2}\ll L$ give the claim, the zero frequency costing $O(L)$ as well. Setting the entire weight to zero at zero is harmless. After expansion we have $\cD(uv)$ times a phase linear in $v$ for fixed $u$. All initial products lift without wraparound.

\subhead{Small Type I moduli.}
If $M\le L^{O(1)}$ on a subsequence, expand $\one_{u\mid z}$ in the characters of $\OO/u\OO$, whose absolute coefficient sum is one. On centred representatives each such phase has Fourier $\ell^1$ norm $O(L^2)$ on $G$. Fix $t$ and combine each pair of vertices indexed by $S$ and $S\cup\{1\}$ for $\varnothing\ne S\subseteq\{2,\ldots,d\}$. The remaining origin is $g(z+te)$ times a linear phase. Gowers--Cauchy--Schwarz bounds the correlation by $\bn g{\mathcal E',G^k}$, since $d-1\ge2$ and linear modulation preserves that norm. Append full directions by Jensen. Summing over $O(M)$ possible $u$ proves the assertion in this case. Passing to a subsequence if necessary, we may henceforth suppose $M$ superlogarithmic.

\subhead{The doubled average.}
For Type II, Cauchy--Schwarz in $v$ removes $\beta$. Open the square and take absolute values after fixing $u,u'$. Largeness implies a large mean over these variables of the absolute values of normalized averages in $v$ of
\[
                  \cD(uv)\overline{\cD(u'v)}
\]
times a linear phase. For Type I one simply has $\cD(uv)$. Expand each dual using its own increments. We apply the simultaneous shifts of Section~\ref{sec:boxes}, targeting $g(Z)$ with $Z=uv+te$. The following list gives all groups. Assign a vertex using several eligible indices to just one, for example the least eligible one. All other variables in each shift are left fixed.

\begin{enumerate}
\item For each remaining line $d_j$ in the first cube, write $h_j=a_jd_j$. On vertices containing $j$ but not $1$, take
\[
 v\mapsto v+\bar u d_j n,\quad
 a_j\mapsto a_j-|u|^2 n,\quad t\mapsto t+s .
\]
Here $n\in[R]_*$ and $s\in\F_P$. The target increment is $|u|^2 n d_j+se$.
\item On vertices containing $j$ and $1$, take $w_0\in[T]_*^2$ and decompose $uw_0=Ae+B d_j$ over $\Z$. Use
\[
        v\mapsto v+w_0,\quad t\mapsto t-A,\quad a_j\mapsto a_j-B .
\]
The target increment is exactly $B d_j$. This is the sole surviving copy of this line.
\item For each full direction $j$ in the first cube make two groups, according to whether the vertex contains $1$. Shift $v$ by $w_0$ and $t$ by $s$. Subtract $uw_0$ from $h_j$ in the first case ($1$ absent) and $uw_0+se$ in the second. Both target increments are $uw_0+se$.
\item In the second cube there is one group for each index $j$, including its first index. For a line $d'_j$, shift $v$ by $\overline{u'}d'_j n$, subtract $|u'|^2 d'_j n$ from its increment and shift the first cube's $t$ by $s$. This gives $u\overline{u'}d'_j n+se$. For a full direction shift $v$ by $w_0$, subtract $u'w_0$ from its increment and shift $t$ by $s$. This gives $uw_0+se$.
\end{enumerate}
Each assigned group is invariant under its indicated shift. All shifts commute as translations for fixed $u,u'$. In Type I omit item 4. There are $2(d-1)$ or $3d-2$ parameters, respectively. In particular the cutoff and phase can be dropped in \eqref{csbox} as described there.

\subhead{Base and line distributions.}
Let $g_u=\gcd(\Re u,\Im u)$, and discard $g_u>L^B$ at a cost $O(L^{-B}+U^{-1})$ in the initial bounded average, by counting lattice multiples. Choose $B$ larger than the exponent of largeness. The map $w_0\mapsto\det(e,uw_0)$ is an integer linear form of coefficient length $\asymp U$ and content at most $2g_u$. This follows from multiplication by $\bar e$ of norm 1 or 2. Its fibres on a square of side $O_d(T)$ have at most $O_d(1+Tg_u/U)$ points, with only $O_d(1)$ possible lifts modulo $P$. Thus the transverse law has mass $O_d(g_u/P)$ per value, since $T\ge U$. This proves the required domination for item 2. Adding an independent $se$ proves the corresponding plane domination in items 3 and 4, and for the enlarged base $uv+te$.

We are left with the fixed lines $\mathcal E'$, some full directions, and entries of the shape
\[
                   se+q_j n e',\qquad n\in[R]_*,
\]
for a fixed complement $e'$ of $e$. Here $q_j=\pm|u|^2$ or $q_j=\det(e,u\overline{u'}d'_j)$ up to sign. Indeed the component along $e$ is absorbed in $s$. After the domination all moments are nonnegative, so that one can restore discarded indices for upper bounds.

\subhead{Averaging the sparse entries.}
In Type II the scalar distributions satisfy the $L^2$ hypothesis of Lemma~\ref{packing}. For $|u|^2$ use $r_2(m)\le4\tau(m)$. For $u\overline{u'}$ its multiplicity at $z\ne0$ is at most $4\tau_{\OO}((z))$. The second moments of both divisor functions on their respective boxes are bounded by powers of $L$, by the divisor estimates or by majorizing $\tau^2$ by the fourfold divisor function. Projection of the Gaussian box of side $O(M)$ onto the indicated nonzero linear form has $O(M)$ points per fibre, so Cauchy--Schwarz gives the same relative $L^2$ bound after projection. We have $R\gg M^{1/3}$ by $M\le X^{3/8}$. Lemma~\ref{packing} now contradicts the hypothesis on $g$.

In Type I there are at most two sparse entries with the same modulus $q=|u|^2$ up to sign. Cauchy--Schwarz, the divisor second moment and boundedness of the nonnegative moments allow replacement by uniform $q\in[M,2M]$, preserving largeness. Lemma~\ref{switch} gives the contradiction. If there are no sparse entries, use the hypothesis on $g$ directly. All possible output orders are bounded in terms of $d$ alone, so a single sufficiently high order suffices by Jensen.
\end{proof}

\section{Lowering the full Gowers degree}\label{sec:full}
Here the number of lines has reached zero. Repeating Proposition~\ref{lower} would require a distinguished line. Instead we use the bilinear method of Pei \cite{Pei}, in the three-shift form developed by Pouly \cite{Pouly,App}. We prove the Gaussian version needed here, including the frequency argument. Throughout Sections~\ref{sec:full}--\ref{sec:bilend}, $U,T$ are length scales with
\[
           U\le T,\qquad UT\asymp N,\qquad U\text{ superlogarithmic}.
\]
We write $I_T=[2T]_*^2$ and $\mathcal U=\{m\in\OO:U\le |m|<\sqrt2 U\}$. A unit of the finite ring $\OO/P\OO$ means an invertible element. In particular, any fixed nonzero rational scalar gives a unit for sufficiently large $P$.

\begin{theorem}[Gaussian bilinear estimate]\label{bil}
Fix $s\ge3$. Let $c_1,\ldots,c_s\in\OO/P\OO$ have pairwise invertible differences. Suppose the $g_i:G\to\C$ and the two weights $\alpha,\beta$ are 1-bounded. If $\bn{g_s}{U^{s-1}(G)}$ is negligible, then so is
\[
       \E_{m\in\mathcal U,n\in I_T,\,x\in G}
            \alpha(m)\beta(n)\prod_{i=1}^s g_i(x+c_i mn).
\]
\end{theorem}
The quantifiers are sequential. The slopes, weights and functions can vary along the sequence. We first explain why precisely this order of uniformity suffices.

\begin{cor}[Full degree lowering]\label{fullstep}
Let $\cD$ be the dual average in Section~\ref{sec:geo} with all $d\ge3$ increments unrestricted. If $\bn{g_{[d]}}{U^{d-1}(G)}$ is negligible, then \eqref{type1} and \eqref{type2} hold for $w=\one_{\mathcal R_N}\cD$, at zero set to zero. This includes the extra factors $1$, $\log\N z$ and $1+b_0(\N z)$ individually.
\end{cor}
\begin{proof}
Write $h_j=x+w_j$ with $x$ uniform in $G$, $w_1=0$ and $w_2,\ldots,w_d$ independent uniform. This parametrization preserves the joint law. For fixed $w$ the vertices of size $r$ give
\[
    G_r(x+z/r),\qquad
    G_r(t)=\prod_{|S|=r}g_S\Big(rt+\sum_{j\in S}w_j\Big).
\]
In particular $G_d$ is a translate and dilation of the single function $g_{[d]}$. A character of $z$ can be put into $G_1,G_2$ since $z=2((x+z)-(x+z/2))$. For polylogarithmic $M$ complete the divisibility condition and the weight as in Section~\ref{sec:geo}. The average over $x,z$ is then bounded by $\bn{G_d}{U^{d-1}}$ by translating $(x,z)$ along the kernels of the other $d-1$ forms. This proves the small case.

For superlogarithmic $M$, take $U=\sqrt M$ and $T=N/U$. Expand the spatial cutoff with the optional factor by the Fourier bound of Section~\ref{sec:geo}. Absorb the phase as above. Apply Theorem~\ref{bil} with $z=mn$, slopes $1/r$, and with $\beta=1$ for Type I. The absolute value in \eqref{type1} is absorbed by $\alpha$. The estimates are uniform in the frozen offsets, since any failing choice could be selected along a subsequence.
\end{proof}

\subhead{The issue in proving Theorem~\ref{bil}.}
At a fixed short factor $m$, summation in $n$ detects frequencies $t$ satisfying $\|mt-b\|\ll L^{O(1)}/T$ on the complex torus. The set of these frequencies moves with $m$. We must turn concentration there into concentration on a single, small set of rational arcs. The next three sections carry this out. The graph argument uses real increments in the space of multipliers, whereas the differences in the argument of the functions must fill a two-dimensional box.

\section{A frequency graph over the Gaussian integers}\label{sec:graph}
Put $\mathbb T_i=\C/\OO$, write $\|t\|$ for the distance to $\OO$ and use $e(t)=\exp(2\pi i\Re t)$. Identify the dual of $G$ with $\mathcal T=P^{-1}\OO/\OO$ by $x\mapsto e(tx)$. We use $\widehat g(t)=\E_x g(x)e(-tx)$. For $B\ge1$ set
\[
  \mathcal M(B)=\big\{t\in\mathcal T:\ \|t-a/q\|\le B/(UT)
       \text{ for some }a\in\OO,\ q\in\Z,\ 1\le q\le B\big\}.
\]
For fixed $C$, $|\mathcal M(L^C)|\ll L^{O_C(1)}$, since $P\asymp UT$.

Take $J_0=\lceil 40U\rceil$ and $\mathcal H_0=(\Z/J_0\Z)^2$, with centred representatives. For a partial map $\theta:\mathcal H_0\to\mathcal T$ define $p_k(\theta)$ as the probability that a uniform $k$-cube is in the domain and that the alternating sum of $\theta$ on it is zero.

\begin{lemma}[Graph estimate]\label{graph}
Suppose the domain lies in $\mathcal U$ and $\|m\theta(m)-b\|\le L^C/T$ there, with $b\in\mathbb T_i$ independent of $m$ but possibly varying with $N$. If $p_k(\theta)$ is large for fixed $k\ge1$, some $m$ in the domain has $\theta(m)\in\mathcal M(L^D)$ for a fixed $D$ depending only on $k,C$ and the exponent of largeness.
\end{lemma}
\begin{proof}
We adapt \cite[Appendix C]{App}. The following reduction allows the integer argument there to handle complex multiplication. Orthogonality gives
\[
 p_k(\theta)=\E_{x\in G}\bn{\one_{\rm dom}(m)e(x\theta(m))}{U^k(\mathcal H_0)}^{2^k}.
\]
Restrict all increments to the real subgroup. The right side can only increase. Indeed with the other increments fixed this replaces the square of a mean by the mean of squared coset means. Averaging over $x$ again, then fixing the imaginary part of the base, gives a row with a large proportion of good $k$-cubes. All subsequent steps $h_i$ are real integers, although the base $m$ is Gaussian.

\subhead{More faces.}
An $l$-cube, $l\ge k$, is good if it lies in the domain and every $k$-face has zero alternating sum. Write $p_l$ for its probability in the chosen row. For every $(k-1)$-subset $A$ of the steps let $v_A$ be the alternating sum on its face at the base. On a good cube the value is unchanged on every parallel face. For each $j\le k$ group the $v_A$ with $j\notin A$ into a vector. Fix all steps other than $h_j$. The vector uses only vertices of the lower $j$-face. Its distribution over bases where the entries are defined is a subprobability $\pi$. The two bases $m,m+h_j$ are independent uniform on the row. Thus good cubes whose common vector has $\pi$-mass below $p_l/(2k)$ have probability at most $p_l/(2k)$, by summing squares of masses. Remove these cubes for each $j\le k$. For fixed steps the remaining joint vector has at most $(2k/p_l)^k$ possible values, since every $A$ misses some $j\le k$. Matching two independent bases by Cauchy--Schwarz gives
\[
               p_{l+1}\ge (p_l/2)^2(p_l/(2k))^k .
\]
Indeed the new step is the difference of the bases and the matched faces give all new $k$-face equations. Hence $p_n$ is large for $n=k(k+2)$. On these cubes the real steps lift to $[-4U,4U]$ and all parallel edges have the same lift, by the choice of $J_0$.

\subhead{An integer calculation.}
For $n$ real steps put $D_h=\sum h_i\partial_{z_i}$ on homogeneous multiaffine polynomials and $z_A=\prod_{i\in A}z_i$. Let $B=k+2$ and
\[
      a_0=\frac{1-1/(8k^2)}{k+1},\qquad
      \lambda=\frac{1+1/(4k)}{k+1}.
\]
We record the following properties for some good cube. They hold outside sets whose probabilities are smaller than $p_n$ in total.
\begin{enumerate}
\item Every $|h_i|$ lies between $U/L^E$ and $4U$. For two fixed disjoint sets $A_1,A_2$ of $2k-1$ indices, $q_0=k!\gcd(|h_{A_1}|,|h_{A_2}|)\le L^{O_k(E)}$, where $h_A=\prod_{i\in A}h_i$. Indeed discard zero or small steps, and cross pairs whose gcd exceeds $L^E$. Each exclusion has probability $O(L^{-E}+U^{-1})$ by counting multiples. The gcd of the two products divides the product of the pairwise gcds. Choose $E$ sufficiently large.
\item On every $B$-subset there are $B-1$ independent integer linear forms killed by $D_h$ with coefficients $O(U^\lambda)$. To see this, discard blocks with a nonzero relation of height at most $U^{a_0}$. A primitive relation of height $t$ costs $O(1/(Ut))$ by eliminating its largest coordinate and counting solutions of the remaining primitive congruence modulo $t$. There are $O_B(t^{B-1})$ choices at height $t$, giving total cost $O_k(U^{-1+a_0(B-1)})$. In the integer box $[0,\lfloor U^\lambda\rfloor]^B$ a fibre of $h\cdot z$ has at least $\gg U^{(B-1)\lambda-1}$ points. In dimension at most $B-2$ separation by $U^{a_0}$ would give $O(U^{(B-2)(\lambda-a_0)})$ by packing. This is impossible since $\lambda+(B-2)a_0>1$. Take differences in this fibre.
\end{enumerate}

For $1\le r\le k$, suppose $w_A\in\mathbb T_i$ for $|A|=r-1$ satisfy
\[
       e_I\equiv\sum_{i\in I}h_iw_{I\setminus\{i\}}\pmod{\OO},
       \qquad |I|=r,\qquad \max|e_I|\le L^{O(1)}/T ,
\]
where the $e_I$ are complex lifts. We claim
\begin{equation}\label{dualcalc}
                  \|q_0 w_A\|\le L^{O(1)}/(UT).
\end{equation}
First $q_0z_A$ has both an integral primitive $P_0$ under $D_h$ and a real primitive $P_1$ with coefficients $O(L^{O(1)}/U)$. For a set $C$ of $r$ indices disjoint from $A$ put
\[
 E_t=\binom rt^{-1}\sum_{\substack{I\subset C\\|I|=t}}\frac{z_I}{h_I},
 \qquad P_C=\sum_{j=0}^{r-1}\frac{(-1)^j}{(j+1)!}E_{j+1}D_h^j z_A .
\]
Since $D_h E_t=tE_{t-1}$, we have $D_hP_C=z_A$. The size bound follows for $P_1=q_0P_C$. Also $k!h_C P_C$ is integral since $(j+1)!\binom r{j+1}$ divides $r!$. For each $\nu=1,2$, take $C_\nu\subset A_\nu\setminus A$ of size $r$, possible since $(2k-1)-(r-1)\ge r$. Then $k!h_{A_\nu}P_{C_\nu}$ is integral with derivative $k!h_{A_\nu}z_A$. B\'ezout on these two coefficients gives $P_0$.

The real kernel in degree $r$ is spanned by products of $r$ differences $z_i/h_i-z_j/h_j$ on disjoint pairs. Indeed on $2r-1$ variables the preceding right inverse for each monomial and equality of dimensions give zero kernel. On more variables the coefficient of the last variable lies in the kernel in degree $r-1$. Expand by induction, extend each product by a difference using the last variable and a spare index, then subtract to eliminate the last variable. The degree-zero case uses the empty product. Now extend the disjoint pairs in any spanning product to disjoint blocks of size $B$. Property 2 expands the product in integral kernel elements of height $O_k(U^{r\lambda})$. Pair each with $e=(e_I)$ by summing coefficients times $e_I$. The pairing is a Gaussian integer by the congruences and has modulus $o(1)$ since $k\lambda<1$ and $U\le T$. Thus the pairing vanishes on the real kernel. In particular
\[
       q_0 w_A\equiv\langle P_0,e\rangle
                    =\langle P_1,e\rangle\pmod{\OO},
\]
which proves \eqref{dualcalc} simultaneously in both coordinates.

\subhead{Descending to the base.}
Write $m_I=m+\sum_{i\in I}h_i$ and $\theta(m_I)=\sum_{A\subseteq I}u_A$ on the torus. Goodness implies $u_A=0$ for $|A|\ge k$. Differencing $m_I\theta(m_I)-b$ yields, for nonempty $I$,
\[
 \left\|m_Iu_I+\sum_{i\in I}h_i u_{I\setminus\{i\}}\right\|
                   \ll_k L^C/T .
\]
Suppose $q_0^{k-r}u_I$ has distance $\le L^{O(1)}/(UT)$ from zero for all $|I|=r$, starting at $r=k$. Multiplication by the Gaussian integer $m_I$ costs $O(U)$. Apply \eqref{dualcalc} to $w_A=q_0^{k-r}u_A$ to obtain the same assertion one degree lower. Reaching degree zero gives the required approximation to $\theta(m)$ with ordinary denominator $q_0^k$.
\end{proof}

\section{Concentration in a moving frequency window}\label{sec:window}
On $\mathcal K=\mathcal H_0\times G$ write $V_m(x)=V(m,x)$ and take Fourier transforms in $x$ only. Say that $V$ has negligible rational mass if for every fixed $D$
\begin{equation}\label{ratmass}
       \E_m\sum_{t\in\mathcal M(L^D)}|\widehat V_m(t)|^2
                 \quad\text{is negligible}.
\end{equation}
\begin{lemma}\label{concentration}
Suppose $V$ is 1-bounded, supported on rows $m\in\mathcal U$, and satisfies \eqref{ratmass}. Suppose also that $\widehat V_m(t)$ is supported in $\|mt-b\|\le L^C/T$ for fixed $C$ and a common $b\in\mathbb T_i$. For fixed $l\ge1$, arbitrary slopes $\theta_i\in\OO/P\OO$ and 1-bounded $g_i$ on $G$, the average
\[
           \E_{m,x} V_m(x)\prod_{i=1}^l g_i(x+\theta_i m)
\]
is negligible. The slopes may repeat.
\end{lemma}
\begin{proof}
We adapt \cite[Appendices A--F]{App}, with real shifts of the slopes and Gaussian horizontal differences.

\subhead{Grouped directions.}
Let $R=\lfloor U^{1/2}\rfloor$, $W_0=\lfloor U/(100(l+2))\rfloor$. For a slope $\theta$ and $n\in\{1,\ldots,R\}$ use the multiset
\[
        A(\theta,n)=\{(w,-(\theta+n)w):w\in[W_0]_*^2\}
                 \subset\mathcal K.
\]
Divide a list of slopes into groups. Each group has an independent uniform $n$, used by all its slopes. Conditional on these shifts, draw increments $u_i$ independently with laws $\mu_{A(\theta_i,n)}$. For a list of total size $k$ write
\[
      \mathcal L(V)=\E_{z,u} V(z)
         \prod_{\varnothing\ne I\subseteq[k]} f_I(z+u_I)
                  =\langle V,Z\rangle,\qquad u_I=\sum_{i\in I}u_i ,
\]
where $z=(m,x)$, the average includes the shifts, and the $f_I$ are fixed 1-bounded functions independent of the shifts and increments. The inner product conjugates the second argument. Write $\mathcal B(V)$ for the pure box moment, with the usual conjugates at all vertices. For $k>0$,
\begin{equation}\label{mixedCS}
              |\mathcal L(S)|^{2^k}\le\mathcal B(S)
\end{equation}
for arbitrary $S$. This is \eqref{mixearly} with the whole tuple of shifts as index. It matters here that the $f_I$ do not depend on that tuple.

If the lemma fails, the single group of all $l$ slopes has large $\mathcal B(V)$. Indeed translating $x$ by $nm$ changes $V_m$ in row $L^2$ by $O(RL^C/T)$ after removal of the scalar $e(nb)$, by Parseval. This error is negligible. For each $n$ the translated correlation has slopes $\theta_i+n$. Apply the simultaneous shifts of Section~\ref{sec:boxes} with entries $A(\theta_i,n)$ to freeze the respective factors. Row representatives do not wrap wherever a translated $V$ is nonzero, since the total displacement in each coordinate is at most $2lW_0$. One can restrict the outer base to the enlarged row box before Cauchy--Schwarz and then enlarge back by positivity. Averaging in $n$ gives the claim. We now have a large $\mathcal L(V)$ with the other vertices copies of $V$ or $\overline V$.

\subhead{Projection of the dual function.}
Given any nonempty list with a large correlation we construct another 1-bounded $W$ on the same rows, in the window of triple width, with $\mathcal L(W)$ large and
\begin{equation}\label{flat}
                   \E_m \max_t|\widehat W_m(t)|^2
                         \quad\text{negligible}.
\end{equation}
Take $Q_*=L^{D_N}$ with $D_N\to\infty$ so slowly that $Q_*=U^{o(1)}$ and \eqref{ratmass} still holds for $\mathcal M(4Q_*)$. Impose the first $j$ savings for the cutoff $4L^j$ before advancing $j$.

On each supported row choose $\theta(m)$ maximizing $|\widehat Z_m(t)|$ in the triple window outside $\mathcal M(Q_*)$, omitting empty rows. Let $S_m$ be $e(\theta(m)x)$ times a unit scalar aligning its correlation with $Z_m$, and zero elsewhere. If the mean maximum were large then \eqref{mixedCS} would imply large $p_k(\theta)$. Indeed averaging over $x$ forces the alternating sum of frequencies to vanish, and each first-coordinate increment has point masses $O_l(U^{-2})$, independently of the shifts. Lemma~\ref{graph} contradicts the choice of $Q_*$. The mean maximum is therefore negligible. Here the first-coordinate increments may be compared with independent uniform increments on $\mathcal H_0$ at cost $O_l(1)^k$. The comparison is made on the indicator of the graph equation, after discarding the scalar phases. Later lists may have $k>l$. No lifting of a sum of $k$ increments is used in this comparison.

We must preserve boundedness up to a fixed power of $L$ even though $D_N$ grows. For $0<a<1/8$ put $\tau_a(t)=(1-\|t\|_{\R/\Z}/a)_+$ on the real circle. Taking the product of $2\tau_{2a}-\tau_a$ in both coordinates gives a function $\phi_a$ equal to one on the square of radius $a$, zero outside radius $2a$, and between zero and one. Its Fourier absolute sum is at most nine by the nonnegative Fourier coefficients of the tents. For $w=L^C/T$, $v=Q_* /(UT)$, set
\[
  P_m(t)=\phi_w(mt-b)
      \left(1-\sum_{t_0}\phi_v(t-t_0)\right),
\]
summing once over all points of $\mathbb T_i$ of additive order $q\le Q_*$. They are separated by at least $Q_*^{-2}$, so the bumps are disjoint.

All centres interacting with the window have the same image $c$ under multiplication by $m$, since that image is within $O(w+Uv)=o(Q_*^{-2})$ of $b$. If there are none the multiplier bound is immediate. Otherwise let $d$ be the additive order of $c$. A contributing centre of exact order $q$ satisfies
\[
                d\mid q,\qquad q\mid d\,\N m ,
\]
the second by multiplication by $\bar m$. For each such $q$ take all centres with $qt_0=0$, $mt_0=c$, then enforce exact order by M\"obius inversion. Including centres whose bumps miss the window does not alter $P_m$, because of the first factor $\phi_w(mt-b)$. Only divisors $a\mid q/d$ occur since $(q/a)t_0=0$ requires $d\mid q/a$. Each resulting set is empty or a coset of a subgroup of the $q$-torsion. The sum of translates of $\phi_v$ over such a coset has Fourier absolute sum at most nine. Indeed for each product of tents the subgroup sum has nonnegative coefficients and value one at zero by separation, and coset translation preserves the norm. The Fourier absolute sum of $P_m$ on $\mathbb T_i$ is thus $O(1+\tau(\N m)^2)$. Restriction to $\mathcal T$ cannot increase it.

Discard rows with $\tau(\N m)>L^E$ for a sufficiently large fixed $E$. Their proportion is $O(L^{-E+O(1)})$ by $r_2(a)\le4\tau(a)$ and the divisor second moment. On the remaining supported rows put $\widehat Z'_m=P_m\widehat Z_m$, zero elsewhere. Fourier inversion gives $\|Z'\|_\infty\ll L^{2E}$. We have $\langle V,Z'\rangle$ large, since the original window is preserved except on $\mathcal M(4Q_*)$ and discarded rows, by \eqref{ratmass} and Cauchy--Schwarz. Thus $\|Z'\|_2$ is large. As $0\le P_m\le1$, $\langle Z',Z\rangle\ge\|Z'\|_2^2$. Divide $Z'$ by $\max(1,\|Z'\|_\infty)$ to obtain $W$. Its spectrum lies in the triple window outside $\mathcal M(Q_*)$, so the row maximum bound proves \eqref{flat}.

\subhead{A difference with both coordinates free.}
Select a group of size $s\ge1$ and one entry of this group. Fix the increments $w'$ of all other groups. Absorb their vertices into the functions on that group, so the target becomes
\[
          F_{w'}(z)=W(z)\prod_{\nu\ne0} f_{0,\nu}(z+\nu\cdot w').
\]
Use the notation $D_u$ of Section~\ref{sec:boxes},
including $D_\varnothing F=F$, and write $K(n)$ for the other $s-1$ entries of this group. For independent shifts $n_0,n_1,n_2$, put
\[
              K_i=K(n_i),\qquad E_i=A(\theta,n_i),
\]
where $\theta$ is the slope of the selected entry. When an $E_i$ occurs twice, each occurrence uses a fresh sample with the same shift.
The first application of Lemma~\ref{sep}, with the copies labelled $0,2$, gives the pure box
on $K_0,K_2,E_0-E_2$. Fix $n_2$ and the increments $u_2$ on $K_2$.
Apply the separation to the pure box of $D_{u_2}F_{w'}$ on
$K(n),A(\theta,n)-E_2$, with only $n$ varying. This gives
\begin{equation}\label{double}
  |\mathcal L(W)|^{2^{4s-2}}
   \le \E_{w',n_0,n_1,n_2,u,z}
     \left|\E_{a\in (E_0-E_2)-(E_1-E_2)}
                D_u F_{w'}(z+a)\right|^2,
\end{equation}
where $u$ consists of the increments on $K_0,K_1,K_2$.
Jensen justifies each average over the fixed choices. This formula includes
$s=1$, when $u$ is empty. The two $E_2$ samples are conditionally
independent given $n_2$.
Each application uses exponent $2^{2s-1}$, because the second application involves $s$ entries after $K_2$ is fixed. In particular $K_2$ occurs just once on the right.

Write a sample of $(E_0-E_2)-(E_1-E_2)$ as $(v,-\theta v+\beta)$ with probabilities $\pi(v,\beta)$ and put $\pi_1(v)=\sum_\beta\pi(v,\beta)$. In \eqref{double} condition the inner mean on $v$ and apply Jensen. Open the conditional square and translate the uniform base to absorb $(v,-\theta v+\beta)$. The resulting horizontal difference has distribution
\[
    \lambda(y)=\sum_{\pi_1(v)>0}\sum_\beta
              \frac{\pi(v,\beta)\pi(v,\beta+y)}{\pi_1(v)}
          \le\sum_v\max_\beta\pi(v,\beta).
\]
This is a probability supported on $y\in[8UR]_*^2$, with $UR=o(P)$. The resulting average is large and has the form
\[
      \E_{n_0,n_1,n_2}\sum_y\lambda(y)J(n_0,n_1,n_2,y),
\]
where, writing $\delta_y=\Delta_{(0,y)}$,
\[
     J(n_0,n_1,n_2,y)=\E_{w',u,z}D_u\delta_y F_{w'}(z).
\]
If $s>1$, this is a mean of nonnegative box moments. If $s=1$, it is independent of the three shifts and can be complex. We then take its modulus after averaging over $w'$ and $z$, before changing the law of $y$.

Let $a=n_0-n_2$, $b'=n_1-n_2$, $D=\max(|a|,|b'|)$ and $g=\gcd(a,b')$ when $D>0$. For clarity, let $w_0,w_1,w_2,w_2'$ be the four first coordinates of the samples, so that
\[
 v=w_0-w_1-w_2+w_2',\qquad
 \beta=-n_0w_0+n_1w_1+n_2(w_2-w_2').
\]
Here $|v|_\infty\le4W_0$ and $|\beta|_\infty\le4RW_0$, so neither coordinate wraps. Given $v,\beta$ the first two samples obey
\[
              -a w_0+b'w_1=\beta+n_2v .
\]
This lifts to an integer equation in both coordinates. There are $O((Ug/D)^2)$ pairs since solutions in either coordinate are spaced by $D/g$ in the larger step and $D\le R$. The two remaining samples have $O(U^2)$ choices in total once their difference is fixed. Dividing by $\asymp_l U^8$ and summing over $v$ gives $\lambda(y)\ll_l g^2/(U^2D^2)$. The event $D=0$ costs $R^{-2}$. The event $Rg/D>L^E$ costs $O(L^{-E})$, since each pair has probability $\le R^{-2}$ and at primitive height $h\le R/L^E$ there are $O(h)$ primitive pairs with $O(R/h)$ multiples. Choose $E$ sufficiently large. On all other triples the density relative to a uniform $y$ in the indicated square is $O_l(L^{2E})$.

We can therefore restore independent uniform shifts after taking $y$ uniform, by positivity when $s>1$ and independence when $s=1$. Expanding the derivatives of the outside factors now gives
\begin{equation}\label{iteratewindow}
              \E_y|\mathcal L'_y(\Delta_{(0,y)}W)|\gg_{\log}1 .
\end{equation}
The new list replaces the selected group by three copies of size $s-1$, omitting empty groups. Its nonzero vertex functions can depend on $y$ but on no new shift or increment. To see this explicitly, expand
\begin{align*}
  D_u\delta_y F_{w'}(z)
   & =\prod_\omega \CC^{|\omega|}(\delta_y W)(z+\omega\cdot u)\\
   &\quad\cdot\prod_{\omega}\prod_{\nu\ne0}
      \CC^{|\omega|}(\delta_y f_{0,\nu})
         (z+\omega\cdot u+\nu\cdot w').
\end{align*}
The sole factor at the origin is $\delta_y W$. This verifies the independence required in \eqref{mixedCS} at the next step. Independently drawn group indices are restored only after the comparison of the conditional laws of $y$.

\subhead{Iteration.}
The new target has window centred at zero of width at most $6w$. For each fixed $t$ its row Fourier coefficient is a sum over $\alpha\in\mathcal T$ of
\[
             \widehat W_m(\alpha)\overline{\widehat W_m(\alpha-t)}
                                e(-(\alpha-t)y).
\]
Its mean square over $y$ is $\ll L^{O(1)}\max_\alpha|\widehat W_m(\alpha)|^2$. Indeed a disk of radius $(UR)^{-1}$ contains $O(L^{O(1)})$ supported $\alpha$. Lift this disk to $\C$. The diameter of its image under $\alpha\mapsto m\alpha-b$ is $O(1/R)=o(1)$. All supported points in that image are within $3w$ of the same lattice point. In the original disk their diameter is therefore $O(w/U)$, so there are $O((1+Pw/U)^2)$ possibilities by the mesh $1/P$. Majorize the uniform $y$-average by a constant times a smooth nonnegative cutoff at scale $UR$ with normalization $(UR)^{-2}$. Summation by parts bounds the kernel by $O((1+UR\|\alpha-\alpha'\|)^{-4})$. A dyadic annulus of radius $2^j/(UR)$ is covered by $O(2^{2j})$ of our disks. Summing $O(2^{-4j}2^{2j})$ bounds each absolute row sum by a power of $L$. Apply the row sum bound and Parseval to the displayed coefficients.

By \eqref{flat} the mean over $y$ of the rational mass in \eqref{ratmass} is negligible for every fixed $D$. Markov's inequality and a slow diagonal choice of $D\to\infty$ give a $y$ with large correlation in \eqref{iteratewindow} and negligible rational mass for every fixed $D$. Indeed we can make the exceptional proportion $o(L^{-c})$ for a lower bound $L^{-c}$ in \eqref{iteratewindow}, while requiring mass at most $L^{-j}$ on $\mathcal M(L^j)$ for slowly increasing $j$. This supplies the new $V$. Each step decreases the integer $\sum_{\rm groups}(3^{s}-1)/2$ by one. At the empty list a large mean contradicts \eqref{ratmass} at frequency zero. This proves the lemma.
\end{proof}

\section{Completing the bilinear estimate}\label{sec:bilend}
We follow the induction of Pei in the form of \cite[Appendix G]{App}. Put $J_T=I_T-I_T$. In this section $m,m'$ are independent uniform in $\mathcal U$, and the $h_i$ are independent uniform in $J_T$.

\begin{lemma}\label{movingenergy}
Let $j\ge1$, let $a_1,\ldots,a_j$ be units modulo $P$, and let $g$ be 1-bounded with $\bn g{U^{j+1}(G)}$ negligible. Put
\[
 G_i=\Delta_{a_i m h_i}\cdots\Delta_{a_1 m h_1}g,\qquad G_0=g.
\]
For every fixed $C>0$ both quantities in \eqref{twoenergies} are negligible.
\begin{equation}\label{twoenergies}
 \max_{t\in\mathcal T}\E_{m,h}|\widehat G_j(t)|^2,\qquad
 \E_h\max_{b\in\mathbb T_i}\E_m
     \sum_{\|mt-b\|\le L^C/T}|\widehat G_j(t)|^2 .
\end{equation}
\end{lemma}
\begin{proof}
At each order prove the fixed-frequency assertion first. For $j=1$ the event $h_1=0$ has probability $O(T^{-2})$. Otherwise $mh_1$ has density of $L^2$ norm $\ll_{\log}1$ relative to uniform measure on $G$, by the Gaussian divisor second moment and the bounded number of lifts of size $O(UT)$. Multiplication by $a_1$ permutes $G$. Thus Cauchy--Schwarz and $|\widehat{\Delta_y g}(t)|\le1$ suffice, since
\[
 \E_{y\in G}|\widehat{\Delta_y g}(t)|^2
 =\sum_{u\in\mathcal T}|\widehat g(u)|^2|\widehat g(u-t)|^2
 \le\bn g{U^2}^4 .
\]
For $j\ge2$, put $H=G_{j-1}$ and $a=a_jmh_j$. To track conjugations, expand the square of the Fourier coefficient at $x$ and $x+y$. This gives
\[
  |\widehat{\Delta_a H}(t)|^2
  =\E_y e(ty)\E_x\Delta_y H(x)\overline{\Delta_y H(x+a)}.
\]
Parseval in $x$ gives
\[
 |\widehat G_j(t)|^2
 =\E_{y\in G}e(ty)\sum_{u\in\mathcal T}
      |\widehat{\Delta_y G_{j-1}}(u)|^2 e(-a_jmh_ju).
\]
Average over $h_j$ first. Outside $\|ma_ju\|\le L^B/T$ the geometric sum over the square costs $O(L^{-B})$ in total, by Parseval. Inside, change frequency to $a_ju$ and apply the preceding order's second assertion with centre zero to $(\Delta_y g)(a_j\,\cdot)$ and coefficients $a_i/a_j$. To justify this after averaging over $y$, note that
$\E_y\bn{\Delta_y g}{U^j}^{2^j}=\bn g{U^{j+1}}^{2^{j+1}}$.
If the mean window mass were large, one could select $y$ with large mass and negligible norm by Markov's inequality and diagonalization, since the mass is at most one. Taking $B$ arbitrarily large proves the first assertion.

Now for each fixed $D$ the mean energy on $\mathcal M(L^D)$ is negligible by the first assertion and the polylogarithmic cardinality. If the second assertion fails, select $h$ with large window mass and negligible $\mathcal M(L^D)$ energy averaged over $m$ for every fixed $D$, by the same diagonal argument. Fix a maximizing $b$ and put $w=2L^C/T$. On the supported rows set
\[
 \widehat V_m(t)=\widehat G_j(t)
    \prod_{\nu=\Re,\Im}\big(1-\|\nu(mt-b)\|_{\R/\Z}/w\big)_+ ,
\]
setting the other rows to zero. Each triangular factor before translation is a normalized interval autocorrelation, with nonnegative Fourier coefficients summing to one. Thus the multiplier is a combination of translations of total absolute weight at most one, so $V$ is 1-bounded. Its inner product with $G_j$ is large by Parseval, since the multiplier is at least $1/4$ in the window and $|\mathcal U|\asymp|\mathcal H_0|$. But $G_j$ is a product of $2^j$ translates of $g$ or $\bar g$ at $x+\theta m$, with slopes $\theta=\sum_{i\in I}a_ih_i$. This contradicts Lemma~\ref{concentration}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bil}]
Write $S$ for the average in the theorem. For $0\le j\le s-2$ put
\begin{align*}
 I_h&=\bigcap_{\omega\in\{0,1\}^j}(I_T-\omega\cdot h),&
 F_{i,m,h}&=\prod_{r=1}^j\Delta_{(c_i-c_r)mh_r}\,g_i\quad(i>j),\\
 B_{m,h}(n)&=\E_x\prod_{i>j}F_{i,m,h}(x+c_i mn),&
 V_j&=\E_{m,m',h}\left|\frac1{|I_T|}\sum_{n\in I_h}
        B_{m,h}(n)\overline{B_{m',h}(n)}\right|.
\end{align*}
The product of difference operators denotes composition. Cauchy--Schwarz in $n$ removes $\beta$ and gives $|S|^2\le V_0$ after expansion. For $j<s-2$ expand both $B$'s, translating $x$ by $-c_{j+1}mn$ and $x'$ by $-c_{j+1}m'n$. The two factors indexed by $j+1$ are independent of $n$. Apply Cauchy--Schwarz in $m,m',h,x,x'$ to discard them. Opening the square in $n$ gives the pair $n,n+h_{j+1}\in I_h$. Undo the translations using $n$ and take absolute values after summing over it. This gives $V_j^2\ll V_{j+1}$ since $|J_T|\ll|I_T|$.

At $j=s-2$, write $d=c_s-c_{s-1}$. Fourier inversion gives
\[
 B_{m,h}(n)=\sum_t b_m(t)e(dmnt),\qquad
 b_m(t)=\widehat F_{s-1,m,h}(-t)\widehat F_{s,m,h}(t),
 \qquad \sum_t|b_m(t)|\le1 .
\]
The rectangle $I_h$ gives a normalized geometric sum $O(L^{-C})$ unless
$\|d(mt-m't')\|\le L^C/T$. For each fixed $h,m',t'$ take the average over $m$ before maximizing over the centre $b=dm't'$. This order keeps the centre independent of $m$. Bound the primed sum by its absolute mass. Cauchy--Schwarz on the unprimed side gives
\[
 V_{s-2}\ll L^{-C}+
 \left(\E_h\max_b\E_m\sum_{\|mdt-b\|\le L^C/T}
       |\widehat F_{s,m,h}(t)|^2\right)^{1/2}.
\]
Apply Lemma~\ref{movingenergy} to $g_s(d\,\cdot)$ with $a_i=(c_s-c_i)/d$, changing frequency to $dt$. Dilation by the unit $d$ preserves the Gowers norm. Since $C$ is arbitrary, this completes the proof.
\end{proof}

\section{A common sieve for both inductions}\label{sec:sieve}
\begin{lemma}\label{sieve}
Let $\cD$ be a 1-bounded test on $G$. Suppose \eqref{type1} and \eqref{type2} hold for $w=\one_{\mathcal R_N}\cD$ with zero omitted, including the optional factors $\log\N z$ and $1+b_0(\N z)$ separately. Then
\begin{equation}\label{pairing}
            N^{-2}\sum_{z\in\mathcal R_N}F(z)\cD(z)
                   \quad\text{is negligible}.
\end{equation}
\end{lemma}
\begin{proof}
We spell out the sieve used here, a version of \cite[Lemma 3.2]{GS}. Work on ideals by summing the test over all four generators of an ideal in the square, assigning zero to generators outside. In a bilinear or divisibility sum this is the element calculation up to a factor four if both factors range over all associates. Coefficients on ideals can be lifted unchanged to elements.

\subhead{The rough weight.}
Let $w$ be the ideal test just described with the additional factor $\log\N z$. For this paragraph $\mathfrak n$ denotes an arbitrary ideal of norm at most $X$. Put $P^-(\mathfrak n)$ equal to its least prime factor under a total order refining norm, with $P^-(1)=\infty$. We write $R_u$ for the indicator of having no prime factor of norm $<u$. Use $u=L^D$, with $D$ fixed and sufficiently large for the desired saving. Two applications of Buchstab's identity give
\begin{align}
 R_Y(\mathfrak n)
 &= R_u(\mathfrak n)\left(1-\sum_{\substack{\PP\mid\mathfrak n\\u\le\N\PP<Y}}1\right)\notag\\
 &\quad+\sum_{\substack{\qq<\PP,\ \PP\qq\mid\mathfrak n\\
                    u\le\N\qq,\ \N\PP<Y}}
           \one_{P^-(\mathfrak n/(\PP\qq))\ge\qq}.\label{buch}
\end{align}
To check this even for repeated factors, if $\mathfrak n$ has a prime factor of norm $<u$, both lines vanish. Otherwise let $k$ count distinct prime factors in the forbidden interval. The first line is $1-k$. For $k\ge1$ the second line has exactly $k-1$ terms, since $\qq$ must be the least such prime and $\PP$ can be any of the others. For $k=0$ the second line is empty.

The first line is the M\"obius divisor sum over squarefree ideals with prime norms $<Y$ and at most one prime norm $\ge u$. Truncate at $D_1=N L^{-D}$. Each discarded divisor contains at least $m=\lfloor\log(D_1/Y)/\log u\rfloor$ distinct prime factors of norm below $u$. The normalized cost, using $O(X/\N\mathfrak d)$ multiples and Mertens' estimate for ideals, is at most
\[
      L^{O(1)}\frac{(\log\log u+O(1))^m}{m!}.
\]
Indeed select $m$ small factors and sum the remaining ideal with reciprocal norm weight up to $X$. Since $m\asymp_D \ell$, this is negligible for every fixed $D$. The retained terms are covered dyadically by \eqref{type1}.

For the second line of \eqref{buch}, if $\N\qq\ge X^{3/8}$ the cofactor has to be the unit ideal, so the product has norm $<Y^2$, contributing negligibly. Otherwise take $\qq$ as the short factor and $\mathfrak v=\mathfrak n/\qq$ as the other. The inner coefficient is
\[
 \sum_{\PP\mid\mathfrak v,\ \N\PP<Y}
          \one_{\qq<\PP}\one_{\qq\le P^-(\mathfrak v/\PP)} .
\]
Order all prime ideals of norm at most $X$ by rank, adjoining $\infty$. Write each comparison as an interval indicator of a rank difference modulo an integer exceeding twice the number of ranks. Fourier expansion costs $O(L)$ per comparison by the geometric sum estimate. Each character separates into a function of $\qq$ and a function of $\mathfrak v,\PP$. This gives separable coefficients of total cost $O(L^3)$ including the $O(L)$ choices of $\PP$ dividing $\mathfrak v$. Now apply \eqref{type2} on each dyadic block. To obtain a prescribed saving choose first the exponents in Proposition~\ref{lower} to cover the logarithmic factors, then $D$ larger than the two resulting thresholds. This proves negligible correlation against $R_Y\log\N\mathfrak n$. Since $Y^3>X$, this is $\Lambda+B$ except for small primes and prime powers of negligible total mass. On a square of a large prime the two half-weights even give exact agreement.

\subhead{The model.}
To handle $(1+b_0)M$ use inclusion--exclusion over prime ideals above $p<Q$, through $\lfloor L^{1/3}\rfloor$ terms. Every retained divisor has norm $\le Q^{2L^{1/3}}=N^{o(1)}$. The first omitted binomial moment is negligible after normalization by the same factorial bound, now with reciprocal prime sum $O(\ell)$. The divisor is squarefree, so its coefficient has modulus at most one before the model prefactor. Apply \eqref{type1} with $1+b_0$. This proves \eqref{pairing}.
\end{proof}

\section{The Fourier base and the ordinary box test}\label{sec:ordinary}

It remains to start the full degree induction at $U^2$. We isolate the part of the ordinary box norm that is needed. Using centred representatives, divide each copy of $\F_P$ into $J$ consecutive intervals of sizes differing by at most one. Refine each interval by the residue of the representative modulo $q$. Let $\Pi_{q,J}$ average over the resulting product cells, with zero extension as usual. Put
\[
 b_D(f)=\max_{1\le q,J\le L^D}\bn{\Pi_{q,J}f}{H,V}
                    \le \bn f{H,V}.
\]
The inequality follows by averaging permutations within each coordinate class independently, since the box norm is invariant under permutations of the rows and columns. The interval refinement lets the test see the slowly varying part of a major arc phase.

\begin{prop}[Fourier base]\label{ordinarybase}
Along any sequence on which $b_D(f)$ is negligible for every fixed $D$, the norm $\bn F{U^2(G)}$ is negligible. The hypothesis holds for the Gaussian prime remainder $f$.
\end{prop}

\subhead{Primes in rectangles.}
For $N^{1/3}\le S\le 2N$, a rectangle $\Omega\subset [-S,S]^2$, $q\in\Z$ with $1\le q\le L^D$, and a unit class $r$ modulo $q\OO$, we use
\begin{equation}\label{rectanglepnt}
 \sum_{\substack{z\in\Omega\cap\OO\\z\equiv r\ (q)}}\Lambda(z)
 =\frac{c_K}{\phi_K(q)}\vol(\Omega)+O_{A,D}(S^2L^{-A})
 \qquad(A>0).
\end{equation}
We give the details of the input. For a character $\chi$ of $(\OO/q\OO)^\times$ extended by zero and an integer $j$, form $\chi(z)(z/|z|)^j$ for $z\ne0$. Summing over the four associates gives zero unless this expression is invariant under units. In that case it descends to a Hecke character on ideals since $\OO$ is principal. Apply \cite[Proposition 8.3]{GS} at norm bound $Z$, with $S\le Z\le 4S^2$ and $|j|\le L^E$ for any fixed $E$. The real-zero term in that proposition is uniformly negligible here. Indeed its primitive modulus $\mathfrak d$ must divide $(q)$, so that $\N\mathfrak d\le L^{2D}$. The stronger zero-free bound \cite[Theorem 1.1]{FK} gives
\[
    1-\beta\gg_K 1/\log\N\mathfrak d\qquad(\N\mathfrak d>1).
\]
There is no nontrivial unramified quadratic character since the class number is one. The conclusion also follows from \cite[(8.3)]{GS} alone. With $\varepsilon=1/(4D+4)$ that estimate gives
\[
   1-\beta\gg_D(\N\mathfrak d)^{-\varepsilon}\ge L^{-1/2},
   \qquad Z^\beta\ll_D Z\exp(-c_D\sqrt L).
\]
Thus the stronger zero-free input is optional if ineffective constants are allowed.

The sum over elements with $0<\N z\le Z$, weighted by $\Lambda(z)$ and the displayed character, is therefore
\[
      4Z\,\one_{j=0}\one_{\chi\ {\rm principal}}+O_{A,D,E}(ZL^{-A}).
\]
For $Z<S$ the trivial bound suffices with error $O(SL)$. Orthogonality and the Erd\H os--Tur\'an inequality for angular intervals, truncated at $L^E$ with $E$ sufficiently large, give \eqref{rectanglepnt} for circular sectors and differences of concentric sectors. The coefficient is $4/\pi$ since the disk of squared radius $Z$ has area $\pi Z$. To pass to rectangles, partition the disk of radius $2S$ into polar cells of radial width at most $S L^{-B}$ and angular width at most $L^{-B}$, using $O(L^{2B})$ cells. Boundary cells have total area $O(S^2L^{-B})$. Apply the sector estimates to the inner and outer unions, taking $B>A+2$ and increasing the savings in those estimates. Proper prime powers cost $O(SL^2)$ by summing over exponents, so \eqref{rectanglepnt} also holds for the weight $\Lambda'$ on prime elements alone. A nonunit class receives only powers of prime ideals dividing $(q)$, of total weight $O_D(L^2)$.

The same rectangle formula holds for $M$ at scale $S=N$. In a unit class omit the primes dividing $q$ from the sieve. The remaining density is
\[
             \prod_{\substack{p<Q\\p\nmid q}}\frac{\phi_K(p)}{p^2}.
\]
Multiplying by $c_K W^2/\phi_K(W)$ and the class density $q^{-2}$ gives $c_K/\phi_K(q)$. Indeed each prime dividing $q$ lies below $Q$, and the unit fraction modulo a prime power depends only on the prime. To justify the density, truncate inclusion--exclusion at consecutive orders near $L^{1/3}$. All combined moduli are $\le qQ^{L^{1/3}+2}=N^{o(1)}$. Summing the boundary errors over all these moduli costs $N^{1+o(1)}$ by complete residue blocks. The first omitted independent term at order $h$ is at most $(O(\ell))^h/h!$, since the excluded fractions are $O(1/p)$. Both errors are negligible after normalization, even with the model prefactor. On a nonunit class $M$ vanishes. Subtracting the formulas and using cell sizes $\asymp P^2/(qJ)^2$ proves that $\|\Pi_{q,J} f\|_\infty$ is negligible uniformly for $q,J\le L^D$. This verifies the box hypothesis.

\begin{lemma}[Matching the correction]\label{match}
For every fixed $A,D>0$, uniformly over rectangles $\Omega\subset[-N,N]^2$, $1\le q\le L^D$ and residue classes $r$ modulo $q\OO$,
\[
       \sum_{\substack{z\in\Omega\cap\OO\\z\equiv r\ (q)}}
                 (B-C)(z)\ll_{A,D} N^2L^{-A}.
\]
\end{lemma}
\begin{proof}
Both weights vanish in nonunit classes, since $Y>q^2$. In a unit class the rectangle formula for $M$ also gives the sum for $C$ with main term
\[
              \frac{c_K}{\phi_K(q)}\int_\Omega b_0(|z|^2)\dd^2 z .
\]
For example, partition into squares of side at most $NL^{-B_1}$ and use the formula on each intersection. On $|z|\ge NL^{-B_1/2}$ the oscillation is $O(L^{-B_1/2})$ since the radial derivative is $O(1/|z|)$ on each smooth piece. The omitted disk costs $O(N^2L^{1-B_1})$, including intersecting cells, so a sufficiently large fixed $B_1$ works.

For $B$ each ordered ideal factorization has four lifts to $uv=z$. Thus sum $\Lambda'(u)\Lambda'(v)/4$ on $uv\in\Omega$, $uv\equiv r\bmod q\OO$ with kernel
\[
        \frac{\log t}{2\log s\log(t/s)}\one_{Y\le s\le t/Y},
              \qquad s=|u|^2,\quad t=|uv|^2 .
\]
We set the kernel to zero off the indicated range. Replace both prime measures by \eqref{rectanglepnt}. To check the error, take dyadic blocks $|u|\asymp S_1$, $|v|\asymp S_2$ meeting the range. Both scales are $N^{1/2+o(1)}$ and $S_1S_2\ll N$. In coordinates divided by their respective scales, partition into squares of mesh $\eta=L^{-B_2}$. Cells meeting a radial boundary or the inverse image of $\partial\Omega$ have total scaled volume $O(\eta)$. Indeed at fixed scaled first factor the product map in the second is a similarity at scale $\asymp1$ after dividing the output by $S_1S_2$. A change $O(\eta)$ in the first variable moves that output by $O(\eta)$, and the rectangle edges in a bounded disk have bounded length. Enlarging by the lattice mesh gives the same bound for normalized lattice counts. On the other cells the kernel varies by $O(\eta L^{O(1)})$. Thus trivial estimates cover the boundary and variation errors for $B_2$ sufficiently large. The $O(L^2\eta^{-4})$ remaining cells and at most $q^2$ pairs of classes cost only fixed logarithmic powers in \eqref{rectanglepnt}.

There are $\phi_K(q)$ pairs of input unit classes with prescribed product. At fixed $u$ put $z=uv$, so $\dd^2v=\dd^2z/s$. Angular integration in $u$ contributes $\pi\dd s$, and $\pi c_K^2/4=c_K$. For $t\ge Y^2$ the remaining integral is
\[
      \frac{\log t}{2}\int_Y^{t/Y}
             \frac{\dd s}{s\log s\log(t/s)}
       =\log\left(\frac{\log(t/Y)}{\log Y}\right)=b_0(t).
\]
Below $Y^2$ it is zero. This proves equality of the main terms.
\end{proof}

\subhead{Minor arcs.}
Call a sequence of frequencies $t\in\mathcal T$ minor if, for every fixed $D$, eventually there is no $a\in\OO$, $1\le q\le L^D$ with $\|t-a/q\|\le L^D/N$.

\begin{lemma}\label{minor}
On a minor sequence $\widehat F(t)$ is negligible.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{sieve} with $\cD(z)=e(-tz)$. To verify \eqref{type1} and \eqref{type2}, suppose a normalized sum is large on a subsequence, with $U=\sqrt M$, $T=N/U$ as before. We have $U\le T$, and in Type II may assume $U$ superlogarithmic by the threshold argument of Proposition~\ref{lower}. In Type I absorb the absolute value by $\alpha$ and set $\beta=1$.

For any fixed $u$ the condition $uv\in\mathcal R_N$ restricts $v$ to a rotated square in $[2T]_*^2$. On any coordinate line the allowed set is an interval, also for the intersection of two such squares. Each optional radial factor has size and total variation $O(L)$ on such a slice, since the squared radius is monotone on each side of its minimum. Omitting zero costs at most two additional jumps. Thus the sum in $v$ against $e(-\theta v)$ with one or two such cutoffs and weights is bounded by
\[
         O\big(L^2 T^2\min(1,(T\|\theta\|)^{-1})\big).
\]
Use the coordinate with larger distance to an integer, partial summation and the geometric series bound. For $U\le L^{O(1)}$ in Type I this forces $\|tu\|\le L^{O(1)}/T$ for some $u$. Multiplication by $\bar u$ gives a forbidden approximation with denominator $\N u$.

Otherwise take $U$ superlogarithmic. Cauchy--Schwarz in $v$ removes $\beta$. Opening the square in $u,u'$ gives the preceding estimate at $\theta=t(u-u')$. Each difference occurs $O(U^2)$ times. Since $U^2T^2=N^2$, largeness forces at least $U^2/L^E$ distinct $d=u-u'$ with $|d|\ll U$ and $\|td\|\le L^E/T$ for some fixed $E$. Two such $d$ differ by a nonzero $h$ of polylogarithmic size by partitioning the box into squares of side $L^{E+2}$. Write $ht=a+\delta$ with $a\in\OO$ and $|\delta|\le 2L^E/T$. For all the selected $d$,
\[
         |d\delta|\ll L^E,\qquad \|d\delta\|\le |h|L^E/T .
\]
Only $L^{O(1)}$ nearest Gaussian integers occur. One of them occurs for a set of diameter at least $U/L^{O(1)}$, by lattice counting. Subtraction shows $|\delta|\le L^{O(1)}/(UT)$. Now $a/h=a\bar h/\N h$ contradicts minor arc membership. This proves the two required bounds and the lemma.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{ordinarybase}]
If some coefficient of $F$ is large, Lemma~\ref{minor} gives on a subsequence $t=a/q+\theta$ modulo $\OO$, with $q\le L^D$, $|\theta|\le L^D/N$ for a fixed $D$. On the cells for $\Pi_{q,J}$ with $J=\lceil L^E\rceil$, the rational phase is constant and the remaining phase oscillates by $O(L^{D-E})$. Freezing costs $O(L^{1+D-E})$. The contribution of $B-C$ is negligible by Lemma~\ref{match}, summed over the cells intersected with $\mathcal R_N$. For $f$, the normalized mass on each cell is bounded in modulus by $\bn{\Pi_{q,J}f}{H,V}$ by box Cauchy--Schwarz against its two coordinate indicators. The $O(q^2J^2)$ cells therefore cost a negligible amount by the hypothesis, taking $E>D$ fixed and sufficiently large compared with the exponent of largeness. This contradiction proves that $\|\widehat F\|_\infty$ is negligible. Finally $\bn F{U^2(G)}^4\le\|\widehat F\|_\infty^2\|F\|_2^2$ by Parseval and $\|F\|_\infty\ll L$.
\end{proof}

\section{How the inductions close}\label{sec:closure}
\begin{prop}[Ordinary box test]\label{test}
For every fixed list in Proposition~\ref{strong} and $A>0$ there exists $D>0$ such that, for all sufficiently large $N$,
\[
 b_D(f)\le L^{-D}\quad\Longrightarrow\quad
 \bn F{\mathcal E,G^k}\le L^{-A}.
\]
The stronger hypothesis $\bn f{H,V}\le L^{-D}$ therefore also suffices.
\end{prop}
\begin{proof}
Work first along a sequence for which $b_D(f)$ is negligible for every fixed $D$. Proposition~\ref{ordinarybase} gives the full $U^2$ base. If $\bn F{U^{d-1}}$ is negligible, expand the $U^d$ moment at its origin and divide all other vertices by a common $O(L)$ upper bound. The opposite vertex satisfies Corollary~\ref{fullstep}. Apply Lemma~\ref{sieve} to the resulting dual function and restore the factor $O_d(L^{2^d-1})$. Thus $\bn F{U^d}$ is negligible for every fixed $d\ge2$.

Now induct on the number of lines, simultaneously for all fixed admissible numbers of unrestricted directions. At a positive number of lines use the identical normalization. This time $g_{\{1\}}$ satisfies the hypothesis of Proposition~\ref{lower} by the induction with one fewer line. That proposition and Lemma~\ref{sieve} give the desired moment. There is no circularity in the orders. The full induction was completed for every fixed order before the first line was added.

If the stated implication failed, take $D=1,2,\ldots$ and increasing counterexamples with $b_D(f)\le L^{-D}$. For each fixed $D_0$ this gives $b_{D_0}(f)\le L^{-D}$ once $D\ge D_0$, contrary to the sequence argument. This proves the proposition, and evaluation of the box test in Section~\ref{sec:ordinary} proves Proposition~\ref{strong}.
\end{proof}

\section{Removing the correction}\label{sec:remove}
Write $A=\Lambda+B-C$, where $C(z)=b_0(\N z)M(z)$ and $C(0)=0$. On $\mathcal R_N$ we have $F=A-M$. Although $A$ can have either sign, $|A-\Lambda|\le B+C$. We use a sieve upper bound with one vertex fixed to exploit \eqref{l1}. Put
\[
             Z_*=\exp(L/\ell^2).
\]
For these upper bounds discard the contribution to $\Lambda$ of powers of prime ideals $\PP$ with $\N\PP<Z_*$. They account for $N^{o(1)}$ elements of the square. Fixing any one vertex costs a factor $O(N^{-2})$ in each normalized cube or square count, so their total contribution is $N^{-2+o(1)}$, even after allowing $O(L)$ per factor. The remaining sum $\Lambda+B+C+M$ is bounded by a constant times
\begin{equation}\label{majorant}
       L\one_{\text{no split }p<Z_*\text{ divides }\N z}
       +(\log Q)\one_{\text{no split }p<Q\text{ divides }\N z}.
\end{equation}
A split prime means a rational prime $p\equiv1\bmod4$. The first term covers $\Lambda$ and $B$, since $Y>Z_*$. The second covers $M$ and $C$ by Mertens' formula in residue classes and $b_0\ll\ell^2/L$. For split $p$, requiring $p\nmid\N z$ excludes both prime ideals above $p$.

\begin{lemma}[Sieve with a fixed vertex]\label{sievefixed}
Fix $z=x+iy\in\mathcal R_N$. Sum the product of \eqref{majorant} at the other vertices in each of the following families, dividing by $N^3,N,N^2$, respectively.
\begin{enumerate}
 \item $z+\omega_1 h_1+i\omega_2 h_2+(1\pm i)\omega_3 h_3$ for $0\ne\omega\in\{0,1\}^3$, with each $h_j$ integral and $|h_j|\le2N$.
 \item $z+kh$ for $k\in K_{j_0}:=\{j-j_0:j\in J,\ j\ne j_0\}$, where $j_0\in J$ is fixed and $h\in[-2N,2N]\cap\Z$.
 \item $z+kw$ for $k\in K_{j_0}$ and $w=a+ib$ with $a,b\in[-2N,2N]\cap\Z$.
\end{enumerate}
Each average is $\ll\ell^{O(1)}$ off a fixed finite union of lines through the origin. On the exceptional lines the trivial $O(L^7)$ bound suffices.
\end{lemma}
\begin{proof}
Expand the product choosing one threshold $T_j$ at each vertex. For each split prime $p$ take $\iota^2=-1$ modulo $p$. Each active vertex rules out two affine hyperplanes in the averaging variables by the two evaluations $i\mapsto\pm\iota$. For the cube, distinct supports preclude proportional normals. For the same support of size at least two, the two normals are independent for odd split primes, by the pairwise unimodularity of the directions. For singleton supports they may coincide only if $p$ divides the determinant of the fixed vertex with the corresponding direction.

In case (2) the forbidden residues for each $k$ are
\[
       -\frac{x+\iota y}{k(\iota)},\qquad
       -\frac{x-\iota y}{k(-\iota)} .
\]
The denominators are units for odd split primes. With the same embedding a collision for distinct $k$ forces $p\mid \N z$. With opposite embeddings a collision for $k,l$ forces
$p\mid\N(z\bar l-\bar z k)$. Each displayed Gaussian linear expression is nonzero as a real-linear map, since vanishing on both $1$ and $i$ would force $k=l=0$. Its real zero set is a line or a point.

In case (3) use $a+\iota b,a-\iota b$ as independent coordinates. The two residues above are now forbidden in their respective coordinates. A pair of lines with different coordinate directions meets in a single point. Within the same coordinate a collision again requires $p\mid\N z$, since every difference of distinct slopes has norm $1$ or $2$.

Consequently there is a fixed nonzero integral polynomial $P_0(x,y)$, a product of the indicated determinants and norms, whose zero set is contained in finitely many lines, such that outside this set the forbidden fraction at $p$ is
\[
         g(p)=2m_p/p+O(p^{-2}+\one_{p\mid P_0(x,y)}/p),
\]
where $m_p$ counts the thresholds above the split prime $p$. We take $g(p)=0$ for all other primes. Omit primes below 31 for the upper bound. Inclusion--exclusion gives an upper bound by a constant times $\prod_p(1-g(p))$ plus a negligible error. Here are details of the truncation. Stop at an even integer $k_0\sim\ell^2/20$. Products of the selected primes have size $\le Z_*^{k_0+1}<N^{1/10}$. For each squarefree modulus $m$ the normalized discrepancy of a residue set in a fixed box is $O(m/N)$ by complete blocks. The sum of the errors is $O(N^{-4/5})$. The first omitted term of the independent model is bounded by $(O(\ell))^{k_0+1}/(k_0+1)!$, negligible even after multiplication by $L^7$.

By Mertens' formula for split primes the product is
\[
 \ll \prod_j(\log T_j)^{-1}
        \prod_{p\mid P_0(x,y)}(1+O(1/p)).
\]
The last factor is $\ell^{O(1)}$ since $0<|P_0(x,y)|\ll N^{O(1)}$ (split the primes at $L$). Multiplying by the coefficients of \eqref{majorant} costs at most a factor $O(\ell^2)$ per vertex after cancellation. This proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{skew}]
Telescope the eighth moments for $f$ and $F$. At a changed vertex fix its value $z$, at a cost bounded by $B(z)+C(z)$. Rebase there, reversing the necessary shifts. Since every corner is in the square, the three scalar increments lift to $[-2N,2N]$ without wraparound. Lemma~\ref{sievefixed} and \eqref{l1} make the difference $O(\ell^{O(1)}/L)$. The $O(N)$ exceptional base points cost $O(L^8/N)$. Apply Proposition~\ref{strong}.
\end{proof}

\section{The axis-parallel count}\label{sec:axis}
\subhead{A four-term inequality.}
For functions $g_j$ on $G$ write
\[
       T(g_0,g_1,g_i,g_{1+i})=
        \E_{z\in G,\,h\in\F_P}\prod_{j\in J}g_j(z+jh).
\]
For any chosen $j_0$,
\begin{equation}\label{gvn}
 |T|\le \bn{g_{j_0}}{((j-j_0)\F_P)_{j\ne j_0}}
                     \prod_{j\ne j_0}\|g_j\|_\infty .
\end{equation}
Indeed for each other $j$ translate $(z,h)$ by $(-js,s)$ with a separate independent $s$. This freezes the $j$-factor and gives \eqref{gvn} by \eqref{csbox}. The list is $H,V,D_+$ or $H,V,D_-$ up to permutation. Restriction of $F$ to $\mathcal A_N$ preserves the required estimates. Multiplication by a 1-bounded factor invariant under one direction is contractive, as is seen by averaging that direction last as an absolute square. Use the two coordinate cutoffs separately.

Apply \eqref{gvn} to replace all four copies of $A$ on $\mathcal A_N$ by $M$. Proposition~\ref{strong} absorbs the three $O(L)$ losses with arbitrarily large savings. With zero extension the group count times $P^3$ equals the integral count with signed side length, because both coordinate differences lift uniquely. Subtract the $h=0$ terms at cost $O(N^2L^4)$ and divide by two. Here the involution $(z,h)\mapsto(z+(1+i)h,-h)$ exchanges the two signs and permutes the vertices. We use this symmetry only on the two complete products.

Now telescope between $A$ and $\Lambda$ at the four corners. At the changed vertex the other three vertices have precisely the form in Lemma~\ref{sievefixed}(2). The bound \eqref{l1} thus costs $O(N^3\ell^{O(1)}/L)$ including the exceptional lines. This order of replacement is useful. Applying \eqref{gvn} directly with just Theorem~\ref{skew} would lose three powers of $L$.

\subhead{The model count.}
Before sieving there are exactly $\sum_{h=1}^{N-1}(N-h)^2=N(N-1)(2N-1)/6$ choices, with leading term $N^3/3$. Write
\[
 \delta_p=\frac{\phi_K(p)}{p^2},\qquad
 \beta_p=\delta_p^{-4}\Pr_{x,y,h\bmod p}
     \big(x+iy+jh\text{ is a unit modulo }p\OO\text{ for all }j\in J\big).
\]
The product of the four model weights has sum
\begin{equation}\label{modelcount}
      \frac{N^3}{3}c_K^4\prod_{p<Q}\beta_p + O_A(N^3 L^{-A})
\end{equation}
for every fixed $A$. Indeed truncate Bonferroni for the union of the bad prime conditions at consecutive even and odd orders near $L^{1/3}$. Each bad fraction is $O(1/p)$, each modulus is $\le Q^{L^{1/3}+2}=N^{o(1)}$, and the boundary cell estimate for the polytope is $O(m/N)$ after normalization. The same factorial estimate as in Lemma~\ref{sievefixed} gives \eqref{modelcount}.

At 2 we require opposite parities of $x,y$ and even $h$, giving $\beta_2=4$. At split $p$ the pair $(x+\iota y,x-\iota y)$ is uniform on $\F_p^2$. For $h=0$ each coordinate avoids one value, while for $h\ne0$ each avoids four distinct values, giving $(p-1)^2+(p-1)(p-4)^2$ allowable triples. At inert $p$ the point $x+iy$ avoids one or four elements of $\F_{p^2}$ respectively. These are the factors of Theorem~\ref{main}. They are positive and $1+O(p^{-2})$ at odd primes. The omitted tail is therefore $O(1/Q)$ in relative terms. This proves \eqref{weighted}.

\subhead{Unweighting.}
There are $O(NL)$ elements generating proper prime powers in the square, by summing the ideal count for each exponent. Each belongs to $O(N)$ axis-parallel squares. Squares with a corner of modulus $<N/L^{10}$ have total weight $O(N^3/L^{16})$ and number $O(N^3/L^{20})$, by the trivial bound on the number of such corners. On the remaining prime elements the weight is $2L+O(\ell)$. Division by $(2L)^4$ proves \eqref{unweighted}.

\section{The count with unrestricted orientation}\label{sec:all}
For comparison, let $S_{\rm all}(N)$ count all geometric squares in $\mathcal A_N$ whose vertices are Gaussian primes, each square counted once. Then
\[
 S_{\rm all}(N)=\frac{c_K^4\sg_{\rm all}}{192}\frac{N^4}{L^4}
                 \left(1+O\left(\frac{\ell^{O(1)}}{L}\right)\right),\qquad
 \sg_{\rm all}=\prod_p\gamma_p ,
\]
where
\[
 \gamma_2=4,\qquad
 \gamma_p=
 \begin{cases}
 \displaystyle\frac{((p-1)(p-3)/p^2)^2}{(1-1/p)^8}
       &p\equiv1\pmod4,\\[5pt]
 \displaystyle\frac{(p^2-1)(p^2-3)}{p^4(1-1/p^2)^4}
       &p\equiv3\pmod4 .
 \end{cases}
\]
\subhead{A full $U^3$ estimate.}
For $z,w\in G$ consider the four vertices $z+jw$, $j\in J$. Fix $j_0\in J$. As in \eqref{gvn}, translate $(z,w)$ by $(-js,s)$ for each $j\ne j_0$, now taking independent $s$ uniform on the whole plane. Each nonzero $j-j_0$ acts invertibly on $G$ since its norm is $1$ or $2$. Thus
\[
 \left|\E_{z,w\in G}\prod_{j\in J}g_j(z+jw)\right|
    \le \bn{g_{j_0}}{U^3(G)}\prod_{j\ne j_0}\|g_j\|_\infty .
\]
The Fourier $\ell^1$ norm of $\one_{\mathcal A_N}$ on $G$ is $O(L^2)$ by the geometric sum bound. Linear modulation preserves $U^3$, so Proposition~\ref{strong} with no lines gives
$\bn{\one_{\mathcal A_N}F}{U^3(G)}\ll_B L^{-B}$ for every fixed $B>0$. Telescoping replaces the four copies of $\one_{\mathcal A_N}A$ by $\one_{\mathcal A_N}M$ with negligible normalized error.

\subhead{Lifting and multiplicity.}
Multiplication by $P^4$ recovers the lattice sum. Indeed $w$ lifts uniquely as the difference between the vertices indexed by $1$ and $0$, with both coordinates of magnitude $<N$. In the two remaining vertex equations the discrepancy between the predicted integral point and the actual lift is zero modulo $P$ and has both coordinates of magnitude $<4N$, hence vanishes. Remove $w=0$ at cost $O(N^2L^4)$. Each nondegenerate square has exactly four parameter pairs, generated by
\[
                       (z,w)\longmapsto(z+w,iw).
\]
These are its four possible starting vertices, since at each vertex the other edge vector must be $iw$ when the first is $w$. The product of four identical vertex weights is invariant under this permutation even for signed weights. Thus we divide each complete sum by four.

In the comparison of $A$ with $\Lambda$ fix the changed corner. The remaining three points have the form in Lemma~\ref{sievefixed}(3). Taking absolute values, the cost away from exceptional lines is
\[
       \ll N^2\ell^{O(1)}\sum_{z\in\mathcal A_N}(B(z)+C(z))
       \ll N^4\ell^{O(1)}/L .
\]
The lines contribute $O(N^3L^4)$ by the trivial estimate.

\subhead{Volume and densities.}
For the complete model product choose the unique representative $w=a+ib$ with $a>0$, $b\ge0$. In a real square of side $N$ the area available to the starting point is $(N-a-b)_+^2$. Thus the four-dimensional volume is
\[
             \int_{a,b\ge0,\ a+b\le N}(N-a-b)^2\dd a\dd b=N^4/12 .
\]
The exact lattice count for all orientations before sieving provides a check on the multiplicity. For $a+b=d$ there are $d$ such directions and $(N-d)^2$ positions, giving
\[
     \sum_{d=1}^{N-1}d(N-d)^2=\frac{N^2(N^2-1)}{12}.
\]
Changing boundary conventions costs $O(N^3 L^4)$. The same inclusion--exclusion as in \eqref{modelcount} applies to this four-dimensional polytope, since the normalized discrepancy for modulus $m$ is still $O(m/N)$. The local factor is $\delta_p^{-4}$ times the probability that $z+jw$ is a unit for all $j\in J$, with $z,w$ independent uniform modulo $p\OO$.

In a field of size $q$ with four distinct slopes, the step zero allows $q-1$ starting points and each nonzero step allows $q-4$. This gives $(q-1)(q-3)$ pairs. For split primes apply this count independently in the two components of size $p$, and for inert primes apply it once with $q=p^2$. At $2$ the base must be a unit and the step must vanish modulo $1+i$. This gives probability $1/4$ and $\gamma_2=4$. The stated factors are positive and $1+O(p^{-2})$ at odd primes. Extending the product to all primes, the sum of the fourfold $\Lambda$ product over geometric squares counted once is therefore
\[
                 \frac{c_K^4\sg_{\rm all}}{12}N^4
                +O\left(\frac{N^4\ell^{O(1)}}{L}\right).
\]
Every point is in $O(N^2)$ squares. Discard proper prime powers and corners of modulus less than $N/L^{10}$ as in Section~\ref{sec:axis}, then divide by $(2L)^4$ with relative error $O(\ell/L)$. This proves the formula for $S_{\rm all}(N)$.

\subhead{Scope.}
The argument gives inverse-logarithmic thresholds. The main loss in the final count comes from removing the balanced semiprimes by absolute values. We make no claim of a power saving in $N$.

\clearpage
\section*{Guide to the proof}
\subhead{The two inductions.}
To read the proof from the square count backwards, start with \eqref{gvn}. One needs arbitrary logarithmic savings for the corrected function $F$, since the other three factors there can each cost a logarithm. The single application of Lemma~\ref{sievefixed} to each changed vertex is postponed until the comparison with the model has been made. This is why an error of order $\ell^{O(1)}/L$ in an eighth moment causes no difficulty.

Proposition~\ref{lower} removes one line. The count of remaining plane directions can grow but is bounded in terms of the input order alone. After the last line one therefore needs all fixed full Gowers orders. Corollary~\ref{fullstep} groups the vertices by $|S|$. It requires uniformity of only the opposite vertex, and reduces the required order by one. Proposition~\ref{test} closes the argument in the reverse order, beginning with $U^2$.

\subhead{The moving centre.}
The second estimate in \eqref{twoenergies} allows its centre to depend on $h$ but requires the same centre throughout the average over $m$. This is why the proof of Theorem~\ref{bil} keeps the primed variables fixed until after averaging over $m$. Inside Lemma~\ref{concentration}, two occurrences of $E_2$ in \eqref{double} share their shift and have independent samples. The comparison with uniform $y$ in \eqref{iteratewindow} is made before fixing $y$ for the next round. These two orders of averaging allow Lemma~\ref{graph} to be used at every stage.

\subhead{Arithmetic inputs.}
The use of a prime ideal theorem with characters is confined to \eqref{rectanglepnt}. Both factors of the balanced semiprime term there have absolute value $N^{1/2+o(1)}$. The argument needs only ordinary integer moduli at most a fixed power of $\log N$. Section~\ref{sec:ordinary} gives both the zero-free estimate and the independent deduction from \cite[(8.3)]{GS}. Kai's linear-pattern theorem \cite{Kai} is included for comparison.\\[10pt]

{}\hfill\texttt{nempnettthrubwell1@gmail.com}

\end{document}